\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=0.93in]{geometry}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Exact lower-tail suprema for capped adapted binary sums with fixed exposure}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For adapted binary observations whose predictable success probabilities
have a common cap \(0<r<1\) and a deterministic almost-sure sum, we
calculate the sharp lower-tail supremum over arbitrary finite
deterministic horizons. A single switch per success allowance
recursively separates cap-residue moves from infinitesimal moves.
The shape induction gives a Bellman inequality for every real allowed
stake and arbitrary filtrations; a finite constructive approximation
attains the supremum in the limit. The exact-grid optimum requires only
two actions per state. Separately, we give a rational mesh error bound
and characterize finite attainment, with quantitative refinements
from an independent mathematical audit. The known zero- and one-allowance
formulas and original all-actions Bellman recursion are prior work.
The result addresses the intermediate-cap problem for higher integer
allowances in Storopoli's preprint. It is not an optimization formula
for a prescribed finite horizon, arbitrary bounded increments, or
an expected rather than pathwise budget.
\end{abstract}

\section{Model and main result}
Storopoli\cite[Eq. (8) and Section 9, p.~28]{storopoli} formulates the
fixed-exposure lower-tail problem for adapted indicators and leaves
open the intermediate-cap case with allowance at least two. The
unrestricted case, allowance zero, the capped allowance-one schedule
(Proposition 18), and the full finite-grid Bellman recurrence are
already available there. Our recursive formula establishes one switch
per allowance with no restriction on how the stake can depend on
auxiliary information. Other adjacent models include sequential
reliability allocation\cite{derman} and generalized moment
comparisons\cite{pinelis}. They have different constraints; the
archived search was limited and does not establish priority. In
particular, only the abstract and report metadata of the reliability
allocation work were available in the frozen comparison.

Fix \(0<r<1\). Let \(X_i\in\{0,1\}\) be adapted to an arbitrary
filtered probability space with predictable probabilities
\(p_i=\mathbb E[X_i\mid\mathcal F_{i-1}]\le r\).
Impose \(\sum_{i=1}^n p_i=a\) almost surely, with deterministic
\(a\ge0\). Take the supremum over every finite deterministic horizon
\(n\ge0\) and every such law, permitting auxiliary information. For
integer \(m\ge0\), denote the supremum of
\(\mathbb P(\sum_{i=1}^n X_i\le m)\) by \(V_m(a)\).
The empty horizon is feasible when \(a=0\). This is the exact
pathwise-budget model, not a prescribed-horizon problem.

\begin{theorem}[Continuous recursion]
Set \(v_j=0\) for \(j<0\), \(v_0(t)=e^{-t}\), \(\sigma_0=0\).
For \(j\ge1\) put \(h=v_{j-1}\), \(t_k=kr\), and generate
\[
 b_0=1,\qquad D_k=b_k-h(t_k),\qquad b_{k+1}=b_k-rD_k.
\]
Let \(B\) linearly interpolate the \(b_k\). Let \(N\) be the first
\(k\) with a strict decrease \(D_{k+1}<D_k\), and set
\[
 \sigma_j=t_N+\max\{u\in[0,r]:B(t_N+u)-h(t_N+u)\ge D_N\}.
\]
The search terminates, the switches are nondecreasing, and, with
\(s=\min(t,\sigma_j)\),
\[
 V_j(t)=v_j(t)=e^{s-t}B(s)+\int_s^t e^{x-t}h(x)\,dx.
\]
Equivalently, the expression maximized over \(0\le s\le t\) has
that maximum at \(s=\min(t,\sigma_j)\). Each tail for
\(t\ge\sigma_j\) is \(e^{-t}\) times a polynomial of degree \(j\)
with leading coefficient \(1/j!\). For every \(0<\varepsilon\le r\),
a finite policy with at most \(\lfloor a/\varepsilon\rfloor+2(m+1)+1\)
trials has probability at least \(V_m(a)-a\varepsilon/2\).
\end{theorem}

The statement concerns exact real comparisons, including ties and
zero residual switches. It does not assume that a numerical root
bracket can decide such ties. The rational mesh enclosure below
avoids these decisions when the inputs are rational.

\section{Shape induction and the switch}
For \(h=v_{j-1}\), \(j\ge1\), assume the following induction
hypothesis. The function starts at one, tends to zero, and
\(h(t)=1-\int_0^t d(x)\,dx\), \(0\le d\le1\). For some integer
\(K\ge0\), \(d\) is constant on each half-open cell
\([t_k,t_{k+1})\) for \(k<K\), with nondecreasing constants and last
constant at most \(d(t_K)\) if \(K>0\). From \(t_K\) onward it is
continuous and nonincreasing, constant on \([t_K,\sigma_{j-1}]\),
where \(t_K\le\sigma_{j-1}<t_{K+1}\). Values at jumps are right-hand
values. This holds for \(h=v_0\) with \(K=0,d=h\).

Define \(b_k,D_k,B\) as in the theorem and put
\(A_k=(h(t_k)-h(t_{k+1}))/r\), the average loss rate in cell \(k\).
Then
\begin{equation}\tag{1}
 D_0=0,\qquad D_{k+1}=(1-r)D_k+rA_k.
\end{equation}
All \(D_k\in[0,1]\), and \(A_k\to0\) since \(h\to0\).
Also \(D_k\to0\): once \(A_k\le\eta\), excess above \(\eta\)
contracts by at most \(1-r\). Some \(A_k>0\), so a positive \(D_k\)
is eventually followed by a strict decrease and \(N\) exists. In each
cell \(k<K\), \(D_k\le A_k\) by (1) and the nondecreasing constants.
Thus \(N\ge K\) and \(D_K\le d(t_K)\), including \(K=0\).

Write
\[
 G_k(u)=B(t_k+u)-h(t_k+u)=D_k+
 \int_0^u[d(t_k+w)-D_k]\,dw.
\]
This is concave on \([0,r]\) since \(d\) is nonincreasing inside
that cell (a jump at its far endpoint has zero integral). It joins
\(D_k\) to \(D_{k+1}\); for \(k<N\),
\begin{equation}\tag{2}
 G_k(u)\ge D_k+(u/r)(D_{k+1}-D_k)\ge D_k.
\end{equation}
At \(k=N\), the superlevel set \(G_N\ge D_N\) is a closed interval
\([0,u_*]\) with \(u_*<r\). By continuity \(G_N(u_*)=D_N\),
even when \(u_*=0\). Put \(\sigma=t_N+u_*\). A positive right
derivative there would contradict maximality, so \(d(\sigma)\le D_N\).
If \(N>K\), then \(\sigma>\sigma_{j-1}\). If \(N=K\), the plateau
through \(\sigma_{j-1}\) and \(D_K\le d(t_K)\) imply
\(\sigma\ge\sigma_{j-1}\). Thus switches are ordered.

Define \(v=v_j\) as \(B\) up to the switch and solve \(v'=h-v\)
thereafter. Distinguish the final-row gap \(D(x)=v(x)-h(x)\)
from the raw grid sequence \(D_k\); these need not agree at post-switch
knots. At \(\sigma\), \(D(\sigma)=D_N\); for \(x\ge\sigma\),
\begin{equation}\tag{3}
 D(x)=e^{\sigma-x}D_N+\int_\sigma^x e^{y-x}d(y)\,dy.
\end{equation}
The weights sum to one and every averaged value lies between
\(d(x)\) and \(D_N\). Hence \(0\le d(x)\le D(x)\le D_N\) and
\(D'=d-D\le0\) on \(x>\sigma\), with the right derivative at
\(\sigma\). A two-sided derivative at the switch is not asserted.
The loss rate of \(v\) is \(D_k\) for cells \(k<N\), then \(D_N\)
from \(t_N\) to \(\sigma\), then \(D(x)\). It satisfies the next
shape hypothesis with \(K=N\), including a zero-length plateau.
Also \(v(0)=1\) and the exponential integral formula gives \(v\to0\)
by splitting at any fixed sufficiently late time; hence \(0\le v\le1\).
Because switches are ordered, \((e^xv)'=e^xh\) is polynomial of degree
\(j-1\) on the open tail, giving the degree and leading coefficient
in the theorem, including the endpoint by continuity.

\section{The Bellman inequality for every real move}
For every \(x\ge0\) and \(0\le p\le r\), the claim is
\begin{equation}\tag{4}
 v(x+p)\ge(1-p)v(x)+ph(x).
\end{equation}
Here \(x\) is the budget after the move. Equivalently the loss
\(v(x)-v(x+p)\) is at most \(pD(x)\). For row zero this is
\(e^{-p}\ge1-p\). For \(j\ge1\) and \(x\ge t_N\), future loss
rates are nonincreasing and the initial rate is at most \(D(x)\)
by the last superlevel interval and (3), proving (4).

For \(x=t_k+u\), \(k<N\) and \(0\le u<r\), a same-cell move costs
\(pD_k\le pD(x)\) by (2). If it crosses the next boundary, let
\(w=u+p-r>0\) be the length in the next cell; no second boundary can
be crossed. Its rate there is at most \(D_{k+1}\), including when
\(k+1=N\). Thus the loss is at most
\[
 pD_k+w(D_{k+1}-D_k)\le
 p[D_k+(u/r)(D_{k+1}-D_k)]\le pD(x).
\]
The first comparison uses \(pu-rw=(r-p)(r-u)\ge0\) and the
nonnegative slope increment. This includes full caps, ties and
\(p=0\).

For the maximum formula, (4) at knots and a final partial cell implies
\(v(s)\ge B(s)\) everywhere by induction on the cell. Small \(p\)
in (4) gives \(v'\ge h-v\) almost everywhere; the function is locally
absolutely continuous. Integrating \((e^xv(x))'\ge e^xh(x)\)
gives \(v(t)\ge e^{s-t}B(s)+\int_s^t e^{y-t}h(y)\,dy\)
for every \(0\le s\le t\). Equality at the stated switch choice follows
from the construction. For allowance one, this recovers Storopoli's
Proposition 18 exactly, including ties: with \(w_k=e^{kr}b_k\), the
recursion maps \(w_k\) to \(e^r[(1-r)w_k+r]\); for \(s=kr+p\),
\(e^sB(s)=e^p[(1-p)w_k+p]\) and \(\int_s^t e^xh(x)\,dx=t-s\).

\section{Arbitrary filtrations and sharpness}
For an admissible process put \(T_i=a-\sum_{\ell\le i}p_\ell\),
\(J_i=m-\sum_{\ell\le i}X_\ell\) and \(Y_i=v_{J_i}(T_i)\).
The finitely many restrictions hold on a common full-measure set;
values may be extended arbitrarily and boundedly on its complement.
By predictability and pathwise budget equality,
\(0\le p_{i+1}\le\min(r,T_i)\) and \(T_{i+1}=T_i-p_{i+1}\) is
\(\mathcal F_i\)-measurable. Continuity in the budget and countable
row index give measurability. The binary conditional identity and (4)
imply
\[
 \mathbb E[Y_{i+1}\mid\mathcal F_i]
 =(1-p_{i+1})v_{J_i}(T_{i+1})+p_{i+1}v_{J_i-1}(T_{i+1})\le Y_i.
\]
At the terminal time \(T_n=0\), \(Y_n\) is precisely the event
indicator \({\mathrm{1}}_{J_n\ge0}\). Iterating gives the upper bound,
with no reduction of an arbitrary filtration to a binary history.

For the converse use independent fresh uniforms, revealing the next
uniform after the predictable stake is chosen. At positive budget
\(t\) and allowance \(j\), prescribe the following actions:
\begin{enumerate}
\item If \(j<0\), spend \(\min(r,t)\) until done.
\item If \(j\ge0,t>\sigma_j\), spend \(p=\min(\varepsilon,t-\sigma_j)\).
\item If \(0<t\le\sigma_j\), write \(t=kr+p\) with integer \(k\ge0\)
and \(0<p\le r\), and spend \(p\). At an exact positive knot use
\(p=r\), not zero.
\end{enumerate}
These state rules are Borel. A success changes the allowance, not the
remaining budget, which is identical on both branches. In rule 3,
\(x=kr\) and both endpoints are on the linear part; (4) is equality.
In rule 2 the loss rate is \(D(y)=v_j(y)-v_{j-1}(y)\) on \([x,t]\),
including zero allowance. Because the two absolute-continuous rows
have derivatives in the same interval \([-1,0]\), their difference is
1-Lipschitz. It is nonincreasing on the tail. The slack in (4) is
therefore at most
\[
 pD(x)-\int_x^t D(y)\,dy\le p^2/2\le\varepsilon p/2.
\]
In negative rows the value stays zero. At every active prefix at
most \(\lfloor a/\varepsilon\rfloor\) stakes can be at least
\(\varepsilon\). At each nonnegative allowance there is at most one
shortened step to its switch and one off-grid residue, unless a
success leaves the row. Allowances never increase. In all negative
rows together there is at most one last shortened move. Thus every
path terminates within the asserted deterministic bound. Pad with
zero stakes; the entire budget is spent even on paths already losing.
Telescoping the conditional slack gives deficit at most
\(a\varepsilon/2\), proving the supremum by sending \(\varepsilon\)
down to zero.

\section{Separate mesh evaluation and finite attainment}
\subsection{Rational enclosure}
For rational inputs choose a positive mesh \(\delta\) dividing \(a,r\).
Restrict each positive mesh state to two actions: \(\delta\) and the
positive residue in \((0,r]\) modulo \(r\). Let \(W\) be the value
of the resulting finite recursion. The original proof gives
\[
 W\le V_m(a)\le\min(1,W+a\delta).
\]
Indeed, use the residue at \(t\le\sigma_j\) and spend \(\delta\)
when \(t>\sigma_j\). A wholly tail move has slack at most
\(\delta^2/2\). A strict straddle \(x=t-\delta<\sigma_j<t\) has
\(x\ge Nr\) because cap knots are mesh points. The loss rate is
\(D(\sigma_j)=D_N\) on \([x,\sigma_j]\), then \(D(y)\). Both are
at least \(D(x)-\delta\) by Lipschitz continuity, giving slack at
most \(\delta^2\). Negative states may use unit moves; the total
error is at most \(a\delta\). Optimizing over the two actions only
improves this policy. The arithmetic operation count is
\(O((m+1)(1+a/\delta))\), not a bit-complexity assertion.

\paragraph{Sharper bound from the independent mathematical audit.}
The archived review independently improves this to
\begin{equation}\tag{5}
 W\le V_m(a)\le\min(1,W+a\delta/2).
\end{equation}
On \([Nr,\sigma]\) the previous rate \(d\) is 1-Lipschitz: since
\(N\ge K\), after \(Kr\) it is constant until its own switch and
then a difference of rows, pasted continuously (the base is exponential).
For a strict straddle, \(u_*=\sigma-Nr>0\) and \(D_N\) equals
its average over this interval by the crossing condition. Thus
\(D_N-d(\sigma)\le u_*/2<1/2\). With \(\alpha=\sigma-x\),
monotonicity gives
\[
 D(x)-D(\sigma)=\int_x^\sigma[D_N-d(y)]\,dy\le\alpha/2.
\]
The straddling slack is at most
\(\alpha^2/2+\int_\sigma^t(y-x)\,dy=\delta^2/2\), and wholly
above-switch moves satisfy the same bound. Summing proves (5).

\subsection{Exact two-action optimum on the mesh}
This theorem is distinct from the error in approximating the continuum.
Let \(r=C\delta<1\) with positive integer \(C\), and budget
\(i\delta\). The optimum over all grid stakes
\(\{0,\delta,\ldots,C\delta\}\) is given by
\(V_{-1,i}=0\), \(V_{j,0}=1\) for \(j\ge0\), and the maximum of
\[
 (1-q\delta)V_{j,i-q}+q\delta V_{j-1,i-q}
\]
over just \(q=1\) and \(q=1+((i-1)\bmod C)\) for positive \(i\).
We use \(V_{j,i}\) here only for the mesh value, not the continuum
\(V_j(i\delta)\). Both actions are feasible, and their cost is linear
in the number of grid states per row.

In row zero the optimum is \((1-\delta)^i\), by unit moves and
\((1-\delta)^q\ge1-q\delta\). For a previous row \(h_i\), write
\(d_i=(h_i-h_{i+1})/\delta\). Assume it starts at one, tends to zero,
\(d_i\in[0,1]\), with constant nondecreasing rates on blocks
\(kC\le i<(k+1)C\), \(k<K\), and thereafter nonincreasing rates
from \(KC\) (the final preceding constant, if any, is at most \(d_{KC}\)).
Define \(b_0=1\), \(S_k=b_k-h_{kC}\), \(b_{k+1}=b_k-rS_k\).
As above \(S_{k+1}=(1-r)S_k+rA_k\), where \(A_k\) is the
block-average rate. The first strict decrease \(N\) exists and
\(N\ge K\). Interpolate by \(B_{kC+l}=b_k-l\delta S_k\).
The successive differences of \(B_i-h_i\) within a block are
nonincreasing, so for \(k<N\) the endpoint chord supplies the bound
\(S_k+(l/C)(S_{k+1}-S_k)\).

Let \(I\) be the first integer after \(NC\) with \(B_I-h_I<S_N\),
which exists by the end of block \(N\). Set \(v_i=B_i\)
\emph{through and including} \(I\); thereafter
\(v_{i+1}=(1-\delta)v_i+\delta h_i\). This endpoint convention is
essential. With \(D_i=v_i-h_i\), \(D_{I-1}\ge S_N>D_I\) implies
\(d_{I-1}<S_N\) and
\[
 D_I=D_{I-1}+\delta(d_{I-1}-S_N)
 \ge (1-\delta)S_N+\delta d_{I-1}\ge d_{I-1}\ge d_I.
\]
For later indices \(D_{i+1}=(1-\delta)D_i+\delta d_i\) lies between
\(d_i\) and \(D_i\) by induction. New loss rates are \(S_k\) on earlier
full blocks, then \(S_N\) from \(NC\) through \(I-1\), then
nonincreasing \(D_i\) from \(I\) on. Contraction implies \(v_i\to0\).
This closes the shape induction with \(K=N\).

For every starting index \(i\), every \(1\le q\le C\), loss from
\(v_i\) to \(v_{i+q}\) is at most \(q\delta D_i\). At \(i\ge NC\)
all future rates are bounded by \(D_i\), and for earlier starts the
block chord and same overlap inequality as Section 3 applies with
\(p=q\delta,u=l\delta\). Equality into a budget through \(I\) uses
the residue from its preceding knot, and beyond \(I\) the unit action.
Conditional iteration as before gives the upper bound, and recursive
use of these actions realizes equality in at most the initial number
of units, followed by zero padding. No continuous switch computation
is needed for this exact finite-grid result.

\subsection{When does a finite law attain the continuous supremum?}
This is distinct from maximizing over the real switch variable \(s\)
and from attaining the finite-mesh optimum. If \(a\le mr\), spend
\(a\) in at most \(m\) stakes each at most \(r\); the event probability
is one. If \(a>mr\), every finite-horizon law has strictly smaller
probability than \(V_m(a)\). To see this, let
\(L_i=Y_i-\mathbb E[Y_n\mid\mathcal F_i]\ge0\). It obeys the recursion
``local slack plus conditional future deficit''. Backward induction
shows strict positivity on \(\{J_i\ge0,T_i>J_i r\}\). At time \(n\)
this event is empty. A zero stake preserves it; a positive stake in
row zero has strict slack by \(e^{-p}>1-p\); a positive stake in
row \(j\ge1\) yields on success \(t-p>(j-1)r\) and a strict deficit
by induction, with positive conditional probability \(p\).
Nonnegativity of the conditional deficit justifies strictness without
any positive uniform lower bound on the random stake.

\paragraph{Separate quantitative refinement from the independent audit.}
The frozen review gives a uniform lower bound for the deficit at any
fixed feasible horizon \(n\) when \(a>mr\). It is not a formula for
the fixed-horizon optimum. Put
\[
 b=\frac{a-mr}{m+1}>0,\qquad q=(1-b/n)^n .
\]
Then
\begin{equation}\tag{6}
 V_m(a)-\mathbb P(S_n\le m)
 \ge e^{-a}(1-e^b q)(1-q)^m>0,\qquad S_n=\sum_{i=1}^n X_i.
\end{equation}
Here \(a\le nr<n\). Starting at time \(i\), the process
\[
 M_k=\prod_{i<h\le k}\frac{1-X_h}{1-p_h},\qquad k\ge i,
\]
is a martingale starting at one and bounded by \((1-r)^{-n}\).
At a bounded stopping time \(\tau\ge i\), the no-success indicator
is \(M_\tau\prod_{i<h\le\tau}(1-p_h)\). If the cumulative spend is
\(c\), the product is at most \((1-c/n)^n\) by AM--GM with padding
by ones. These hold pathwise even with auxiliary information.

Induct on \(j\) at all deterministic times, showing
\(L_i\ge e^{-a}(1-e^b q)(1-q)^j\) on
\(\{J_i=j,T_i\ge jr+(j+1)b\}\). At row zero, take \(\tau=n\).
The conditional no-success probability is at most \((1-T_i/n)^n\)
by the martingale identity. The function \(e^t(1-t/n)^n\)
decreases on \([0,n)\), and \(b\le T_i\le a\), proving the base.
For \(j>0\), stop at the first further success or first cumulative
additional spend at least \(b\), whichever occurs first, capped at
\(n\). Count a success on the crossing trial as a hit. On no hit the
spend is at least \(b\), so the conditional no-hit probability is at
most \(q\) by bounded optional sampling. On a hit the spend is less
than \(b+r\), giving \(J_\tau=j-1\) and
\(T_\tau>(j-1)r+jb\). The induction applies at \(\tau\) by partition
on its finitely many times; nonnegative supermartingale \(L\) then
satisfies \(L_i\ge\mathbb E[L_\tau\mid\mathcal F_i]\), supplying the
next factor \(1-q\). The initial threshold holds with equality. This
proves (6), also a bound for the fixed-horizon supremum.

For fixed \(a,m,r\), \(1-e^bq=b^2/(2n)+O(n^{-2})\). For sufficiently
large \(n\) the constructive policy with
\(\varepsilon=a/(n-2(m+1)-1)\) gives the reverse order upper bound on
deficit. Accordingly the loss to the fixed-horizon supremum is
\(\Theta(1/n)\) for fixed parameters with \(a>mr\); no limiting
leading constant or uniform joint asymptotic follows.

\section{Examples and formal scope}
For \(j=2,r=1/2\), write \(z=e^{-1/2}\), \(w=(1+z)/2\). The
known first-row formula has switch 1 and is one through \(1/2\),
linear to \(w\) at 1, followed by
\(h(t)=e^{1-t}w+(t-1)e^{-t}\). The next row's knots through 2 are
\(1,1,1,b_3=(1+w)/2,b_4=(b_3+h(3/2))/2\).
Their gaps satisfy \(D_0=D_1=0<D_2<D_3<D_4\) and
\(D_4>-h'(2)=we^{-1}\), giving switch 2. For \(y=t-2\ge0\),
\(V_2(t)=e^{-y}[b_4+yh(2)]+(y^2/2)e^{-t}\).

For \(r=3/4\), \(e^r>2\), the known first row has switch \(r\),
is one through \(r\) and then \(h(t)=e^{r-t}+(t-r)e^{-t}\).
Now \(D_0=D_1=0\), \(D_2=1-h(2r)>0\), and
\(-h'(2r)>D_2>[h(2r)-h(3r)]/r\). Thus \(N=2\) and the interior
positive root \(u\) of \(h(2r)-h(2r+u)=uD_2\) lies strictly inside the cell. Row two is one through
\(2r\), then \(1-(t-2r)D_2\) through \(\sigma=2r+u\).
For \(y=t-\sigma\ge0\), it is
\(V_2(t)=e^{-y}[1-uD_2+yh(\sigma)]+(y^2/2)e^{-t}\).
Rounding a strictly interior switch to a knot is not generally valid.
The independent audit also checks exact tie and zero-residual examples:
for row one at \(r=e^{-r}\) the positive grid-gap tie gives
\(N=2,\sigma=2r\); at \(r=\log 2\) the switch is \(r\), with gap
left derivative \(1/2\) and right derivative zero. This is why (3)
and the induction specify the one-sided derivative at the switch.

\paragraph{Formal scope.}
Lean 4.24.0 with Std verified eleven conditional algebra/finite-tree
declarations, including cell crossing and overlap implications,
conditional upper and lower inequalities for legal trees, the local
grid transition, and finite-tree strictness under the corresponding
local hypotheses. The independent Scope.lean checks the equivalence
between the geometric cell predicate and a pointwise Bellman inequality
under stated scalar hypotheses; establishing the predicate is still
a substantive analytic obligation. Both archived sources were replayed without changes using Lean 4.37.0-rc1 and Std, with all twelve named declarations (eleven original plus one independent) depending only on standard principles. The development does not instantiate the
continuous exponential candidate, derive the switch shape, construct
the near-optimal policy or its deterministic horizon, prove the
continuous supremum or formalize arbitrary filtered spaces. These are
paper arguments. No full formal certification or external human
peer review is asserted. No new numerical replay is claimed. The separate Lean check is scoped to those named declarations.

\section*{Scope and disclosure}
The source's higher-allowance fixed-budget intermediate-cap question
is addressed by the analytic recursion. The separate exact-grid,
mesh-error and nonattainment results have the precise scopes stated
above; the stronger mesh and fixed-horizon deficit estimates are
attributed to the frozen independent model-based audit. The known
one-allowance, zero-allowance and unrestricted results are retained
as prior work. I designed the AI orchestration, including the instructions and verification steps used throughout the research. AI assistance contributed to mathematical exploration, exact finite tests, independent model-based review, and manuscript preparation. Independent human peer review has not occurred. This source-only edition contains the analytic proofs and illustrative formulas; supplementary computational diagnostics are omitted. No code or data certificate is required by the stated theorems.

\end{document}